\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[expansion=false]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1.05in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Beal's conjecture follows from Baker's explicit abc conjecture},
  pdfauthor={Akram Younso},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={Blue},
  pdfcreator={LaTeX via pandoc}}

\title{Beal's conjecture follows from Baker's explicit abc conjecture}
\author{Akram Younso}
\date{7 December 2026 (revised)}

\begin{document}
\maketitle
\begin{abstract}
We give a computer-assisted implication from Baker's explicit abc
conjecture to Beal's conjecture, using the cited generalized Fermat
preprints and their stated finite computations. The last signature is
(3,5,11). The Baker height bound and oriented residual trace
restrictions reduce it to two finite congruence problems, both exhausted
with zero survivors in two implementations. The proof does not assume
GRH. Ordinary abc alone and unconditional Beal are not asserted.
 We also prove an independent implication from the single numerical inequality \(C\le 1024\operatorname{rad}(ABC)^{5/4}\), using classical classifications and two exact exhaustive replays.
\end{abstract}

\section{Statement and proof
dependencies}\label{statement-and-proof-dependencies}

Let \(A+B=C\) with \(A,B,C\) pairwise coprime positive integers and
\(C>2\). Write \(R=\operatorname{rad}(ABC)\) and \(k=\omega(R)\). The
hypothesis in this paper is specifically \[
  C<\frac{6}{5}R\frac{(\log R)^k}{k!}.
\] It is Baker's explicit abc conjecture in the form used by Laishram
and Shorey {[}1{]}, restricted to \(C>2\).

\textbf{Theorem.} Under this hypothesis there is no primitive positive
solution of \(a^x+b^y=c^z\), with \(x,y,z\geq 3\). The proof uses the
literature theorems and explicit computations identified below.

Primitivity is equivalent to pairwise coprimality here: a prime dividing
two bases must divide the third. The bases in a primitive positive
solution are nonunits. If one input is 1, the other input and output
would be consecutive nonunit powers, whose only possibility is \(8,9\)
by Mihăilescu; the exponent of 9 would be 2. Two inputs equal to 1 are
also impossible. Normalize each exponent to 4 or an odd prime dividing
it, absorbing the remaining power into its base.

Laishram--Shorey {[}1, Theorem 4 and §8{]} reduce the normalized problem
to the cubic--quartic and cubic--quintic signatures. The
\href{proof/detailed-proof.md}{detailed reduction} gives a separate
exact reciprocal gate \(1/x+1/y+1/z>4/7\) and covers the two-cube family
by an explicit cutoff and known small exponents, including the
fourth-power case. It supplies explicit Baker height certificates and
exhaustions for the larger cubic--quartic and cubic--quintic signatures.
In particular the cubic--quartic family with prime exponent at least 17
and the cubic--quintic family with prime exponent at least 13 are
excluded. The known classical results for the remaining standard
signatures are used in their signed or positive form as appropriate; see
§§6.206--6.213 of the detailed proof.

This leaves four obligations, addressed as follows.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Signature
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Input or proof
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\((3,4,11)\) & Jaswal's GRH-free classification of \(u^2+v^3=w^{11}\)
{[}2, Theorem A{]}, specialized to square \(u\). \\
\((3,4,13)\) & The square specialization of the descent in {[}2,
§§16--17{]}, with the GRH-dependent class-number step bypassed by the
local-image argument below. \\
\((3,5,7)\) & Chocian {[}3, Theorem 1.1{]} gives the signed primitive
exclusion; Jaswal {[}4{]} gives a separate proof with the cited
septic-field input. \\
\((3,5,11)\) & The terminal search below, with the exact modular
reduction in the \href{proof/detailed-proof.md}{supporting proof}. \\
\end{longtable}

\section{The square specialization at
13}\label{the-square-specialization-at-13}

Write \(a^2+b^3=c^{13}\) with \(a\) a square. The symplectic comparison
in {[}5{]} excludes the conductor-96 packet for this specialization. In
each remaining packet, use the quadratic extension \(L/F\) and its
involution from Jaswal's descent. The base \(F\) contains \(\mu_3\). Let
\(S\) consist of the primes above \(2,3,13\), let \(U\) be the minus
\(S\)-unit space modulo cubes, and let \(G=L(S,3)^-\) be the full minus
space of cube classes with valuations divisible by 3 outside \(S\).
Write \(\ell\) for simultaneous localization to the minus local
cube-class space \(D\) at \(S\).

The summed cubic Hilbert pairing is perfect on \(D\): the full local
pairing is perfect and the involution preserves it, so its two
eigenspaces are orthogonal. By Hilbert reciprocity every element of
\(\ell(G)\) pairs trivially with \(\ell(U)\): away from \(S\) both
entries can be represented locally by units at residue characteristic
different from 3. If \(s\) is the number of split \(S\)-places of \(F\)
in \(L\), the Dirichlet \(S\)-unit rank difference is \(14+s\) and the
minus local dimension is \(28+2s\). The local dimension count uses two
coordinates per split place, plus the total 3-adic degree \(28\). There
is no minus contribution from 3-power roots of unity to the unit rank.

The explicitly computed \(S\)-unit subgroups satisfying the local Selmer
conditions in {[}2{]} have dimensions and ranks of restriction at 3 both
\(2,4,2\), respectively. These are ranks on the explicit unit subspaces,
not a claim about the class group. An element in the kernel of
\(\ell|_U\) satisfies all local Selmer conditions, so the equal ranks
imply \(\ell|_U\) is injective. Consequently \[
  \ell(U)\subseteq\ell(G)\subseteq\ell(U)^\perp=\ell(U).
\] Thus every possible tuple of local Kummer images is already seen in
the computed unit subgroup, without a class-number hypothesis. The leaf
computation in {[}2, Proposition 17.4 and Supplement Table S35{]} leaves
the two disks \(j\in-216+3^7\mathbf Z_3\) and
\(j\in-13824+3^6\mathbf Z_3\), and no leaf for the third comparator. In
these two disks \(3\nmid c\) and \(1-j/1728=a^2/c^{13}\) has valuation
2: it differs from \(9/8\) or \(9\) by a term of valuation at least 4 or
3, respectively. Thus \(v_3(a)=1\), impossible for a square. This bypass
establishes the square specialization, not the general exponent-13
classification in {[}2{]}.

\section{\texorpdfstring{The terminal signature
\((3,5,11)\)}{The terminal signature (3,5,11)}}\label{the-terminal-signature-3511}

Use the signed equation \(X^5+Y^3=Z^{11}\), with \(Z\geq2\) by
simultaneous negation if necessary. The Baker bound from the exact
interval certificate gives \[
  \max(|X|^5,|Y|^3,Z^{11})<10^{85}.
\] We use the wider box \(-10^{17}<X<10^{17}\),
\(2\leq Z\leq55\,000\,000\). The modular reduction in the detailed proof
(§6.228 and its supporting notes), using the Frey curve and
level-lowering inputs {[}6,7{]}, leaves direct congruences to just two
reference surfaces, at \(t=-X^5/Y^3=-1/8,9/8\). Both opposite
real-multiplication orientations are excluded at 19. The two direct
congruences impose the following singleton good-reduction residues at
the stated primes; the oriented computation admits both nodal signs and
checks that the nodal alternative is absent for each listed prime.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Reference \(t\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Rational primes
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Necessary congruences
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(-1/8\) & 19, 41, 59, 89, 151, 239, 379, 401 & \(9X^5=Z^{11}\),
\(9Y^3=8Z^{11}\) \\
\(9/8\) & 19, 31, 61, 71, 101, 109, 139, 149, 199, 239, 281 &
\(X^5=9Z^{11}\), \(Y^3=-8Z^{11}\) \\
\end{longtable}

At every listed prime \(Z\) is a unit. The table follows by solving for
\(X^5,Y^3\) from the singleton \(X^5/Y^3\) and their sum. For each \(Z\)
in the box first require a fifth and a cube residue at each listed
prime. For each remaining \(Z\), combine the complete fifth-root lists
by CRT and lift every resulting residue to the entire signed \(X\)
interval. For every lift test that \(Z^{11}-X^5\) is a cube residue
modulo 9, 27 and every additional prime below 215 congruent to 1 modulo
3, and that \(\gcd(X,Z)=1\). These necessary conditions reject every
pair:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Reference \(t\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Eligible \(Z\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
CRT classes summed over \(Z\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Signed lifts
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Survivors
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(-1/8\) & 14,437 & 1,804,625 & 16,087,117 & 0 \\
\(9/8\) & 24 & 75,000 & 5 & 0 \\
\end{longtable}

The independent Python enumeration and C++ enumeration agree, including
counts before the final filters. The Python program derives the prime
lists from all 60 oriented trace rows and uses a two-prime CRT on \(Z\)
first. The C++ program scans consecutive \(Z\) and was rerun in reverse
CRT and filter order. This is a joint exhaustive calculation, not a
claim that either modular branch fails at an individual completion.
Together with the preceding cases it proves the stated implication.

\section{An alternative using one numerical abc constant}\label{one-abc-constant}

\textbf{Theorem.} Suppose every positive coprime sum \(U+V=X\) satisfies \(X\leq 1024\,\operatorname{rad}(UVX)^{5/4}\). Then Beal's conjecture holds. It is enough to assume the bound on triples in which all three terms are nontrivial powers with exponents at least three. This is a separate numerical hypothesis, not a consequence of ordinary abc with an unspecified constant and not a claimed consequence of Baker's inequality.

\textit{Proof.} Sort the normalized exponents as \(a\le b\le c\), and write \(S=1/a+1/b+1/c\). As above the bases are at least two. Thus \(2^c\le X\) and \(\operatorname{rad}(UVX)\le X^S\). If the two smaller exponents are both three and \(c\ge11\), the hypothesis gives \(c/6-5/4\le10\), so \(c\le67\). All these two-cube signatures, including smaller exponents, are excluded by the signed classification summarized in Bennett--Bruni--Freitas [8, Theorem 1.1].

In all other cases \(1/a+1/b\le7/12\). If \(c\ge43\), the same inequality gives \(13c/48-5/4\le10\), a contradiction. Thus \(c\le41\). The classical signed fourth-power and two equal power results [9,10], and the classifications in [11,12], exclude \((3,4,4)\), \((4,4,c)\), \((3,5,5)\), \((3,4,5)\), and \((3,4,7)\). Their exact scope and treatment of signs are recorded in the accompanying proof.

Every remaining row has \(d=4abc-5(ab+ac+bc)>0\), giving the explicit bound
\[
                       X\le 2^{\lceil40abc/d\rceil}.
\]
Enumerate all bases \(y,z\ge2\) of the \(b,c\) terms within that inclusive height bound. A primitive solution requires \(\gcd(y,z)=1\) and one of \(y^b+z^c\) and \(\lvert y^b-z^c\rvert\) to be an \(a\)-th power of a base at least two. This tests all orientations. On 85 nonempty exponent rows both implementations exhaust \(12{,}552{,}511\) base pairs and find zero primitive hits. The BigInt implementation uses only exact power residues for filtering; the independent C++17 implementation uses no modular filters. The \href{https://github.com/Aky-lab/beal-from-baker-abc/releases/tag/v1.1.0}{versioned supplement} gives the full proof, source code and exact replay instructions. \(\square\)

\section{Reproducibility and disclosure}\label{reproducibility-and-disclosure}

Project direction and correspondence: \textbf{Akram Younso}.
Corresponding-author email:
\href{mailto:AkramYounso@protonmail.com}{\nolinkurl{AkramYounso@protonmail.com}}.

The \href{https://github.com/Aky-lab/beal-from-baker-abc/releases/tag/v1.1.0}{immutable release} contains the detailed proofs and computational supplements. The \href{https://github.com/Aky-lab/beal-from-baker-abc/blob/v1.1.0/REPRODUCIBILITY.md}{replay guide} gives executable commands
and the oriented transcript digest. The proof cites, rather than
independently reconstructs, some finite arithmetic in the source
preprints, particularly the \(S\)-unit and local-disc computations at
13. The full chain is not currently kernel-formalized or independently
peer-reviewed. OpenAI's Dot was used for research assistance, writing,
programming and computational checks. This version is a research
preprint, not a claim that Beal follows from ordinary abc or that the
conjecture has been proved unconditionally.

\section{References}\label{references}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  S. Laishram and T. N. Shorey, \emph{Baker's explicit abc-conjecture
  and applications},
  \href{https://arxiv.org/abs/1112.2461}{arXiv:1112.2461}.
\item
  M. Jaswal, \emph{New exponents for the generalized Fermat equation
  \(x^2+y^3=z^n\)},
  \href{https://doi.org/10.5281/zenodo.23088578}{Zenodo 23088578};
  \href{https://doi.org/10.5281/zenodo.23088537}{programs and data}.
\item
  P. Chocian, \emph{The primitive generalized Fermat equation
  \(x^3+y^5=z^7\)},
  \href{https://arxiv.org/abs/2609.26996}{arXiv:2609.26996}.
\item
  M. Jaswal, \emph{The generalized Fermat equation \(X^5+Y^3=Z^7\)},
  \href{https://doi.org/10.5281/zenodo.22949748}{Zenodo 22949748}.
\item
  N. Freitas, B. Naskręcki and M. Stoll, \emph{The generalized Fermat
  equation with exponents \(2,3,n\)},
  \href{https://arxiv.org/abs/1703.05058}{arXiv:1703.05058}.
\item
  A. Pacetti and L. Villagra Torcomian, \emph{On the generalized Fermat
  equation of signature \((5,p,3)\)},
  \href{https://arxiv.org/abs/2512.17845v1}{arXiv:2512.17845v1},
  especially Theorem 7.8.
\item
  M. Jaswal, \emph{Real multiplication and the generalized Fermat
  equation \(x^5+y^3=z^p\)},
  \href{https://doi.org/10.5281/zenodo.23149237}{Zenodo 23149237}.
\item M. Bennett, C. Bruni and N. Freitas,
  \href{https://personal.math.ubc.ca/~bennett/BeBrFr-final.pdf}{Sums of two cubes as twisted perfect powers, revisited}, Theorem 1.1.
\item O. Kihel and C. Levesque, \href{https://doi.org/10.4153/CMB-2002-028-1}{On a few diophantine equations related to Fermat's Last Theorem}, Theorems 1.6 and 2.1.
\item M. Bennett, J. Ellenberg and N. Ng, \href{https://www.cs.uleth.ca/~nathanng/RESEARCH/BeElNgdraftFINAL.pdf}{The Diophantine equation \(A^4+2^\delta B^2=C^n\)}, Theorem 1.
\item S. Siksek and M. Stoll, \href{https://arxiv.org/abs/1103.1979}{Partial descent on hyperelliptic curves and the generalized Fermat equation \(x^3+y^4+z^5=0\)}.
\item B. Poonen, E. Schaefer and M. Stoll, \href{https://arxiv.org/abs/math/0508174}{Twists of \(X(7)\) and primitive solutions to \(x^2+y^3=z^7\)}, Theorem 1.1.
\end{enumerate}

\end{document}